\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.32in,textheight=9.10in,hcentering,top=0.98in,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\newcommand{\PaperTitle}{Finiteness in the generalized Brocard--Ramanujan problem}
\newcommand{\PaperSubtitle}{The least coefficient height of a polynomial representing a factorial}
\newcommand{\PaperAuthor}{Adam Henriksson}
\usepackage[hidelinks,bookmarksnumbered,unicode,
 pdftitle={Finiteness in the generalized Brocard–Ramanujan problem},
 pdfauthor={\PaperAuthor},
 pdfsubject={\PaperSubtitle}]{hyperref}
\makeatletter
\renewcommand{\@settitle}{%
  \global\topskip=20pt\relax
  \begingroup\centering\normalfont
  {\fontsize{15.1}{18}\selectfont\bfseries\@title\par}%
  \vskip 6pt
  {\fontsize{12.2}{15}\selectfont\PaperSubtitle\par}%
  \endgroup}
\renewcommand{\@setauthors}{%
  \vskip 10pt
  {\centering\normalfont\normalsize\authors\par}%
  \vskip 6pt}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{-17pt plus 3pt minus 2pt}{8pt}%
  {\normalfont\fontsize{13.4}{16}\selectfont\bfseries\centering}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{-14pt plus 2pt minus 1pt}{5pt}%
  {\normalfont\fontsize{11.55}{14}\selectfont\bfseries\raggedright}}
\def\@secnumfont{\bfseries}
\makeatother

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\calH}{\mathcal H}
\DeclareMathOperator{\rad}{rad}

\newtheoremstyle{result}
  {10pt plus 2pt minus 2pt}{9pt plus 2pt minus 1pt}
  {\normalfont}{}{\bfseries}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\proofstep}[1]{%
  \par\addvspace{7pt}\noindent\emph{#1.}\enspace\ignorespaces}
\newcommand{\paperspacing}{%
  \setlength{\parskip}{2.8pt plus .6pt minus .4pt}%
  \setlength{\parindent}{1.2em}%
  \setlength{\abovedisplayskip}{8.5pt plus 1.5pt minus 1pt}%
  \setlength{\belowdisplayskip}{8.5pt plus 1.5pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{5pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1pt minus 1pt}%
  \setlength{\jot}{5pt}}

\title{\PaperTitle}
\author{\PaperAuthor}
\date{25 December 2026}
\newcommand{\ka}{\kappa}
\newcommand{\eps}{\varepsilon}
\newcommand{\Near}{\mathcal D}

\begin{document}

\begin{abstract}
Let $P\in\Z[X]$ have degree $d\ge2$. We prove that $P(m)=n!$
has only finitely many solutions $(n,m)\in\Z_{\ge0}\times\Z$.
If $P$ is unbounded above, the distance from $n!$ to the nearest
value of $P$ at an integer is $(n!)^{1-1/d+o(1)}$.

For fixed $d$ and large $n$, the least coefficient height of a
degree-$d$ integer polynomial representing $n!$ is the $d$th-power-free
part of $n!$. Allowing an error of at most $(n!)^{1-1/d-\eps}$ for
fixed $\eps>0$ leaves this minimum unchanged. We determine all the
errors attained at this height.

If $P(m)=n!$ and the height of $P$ is at most $(n!)^{1/(2d+1)-\eps}$,
then for large $n$ the polynomial $P$ is an integer multiple of the
$d$th power of a linear polynomial. We count these representations
and study shifted factorials and products of factorials.
For monic quadratics representing $n!$ the least height is $(n!)^{1/4+o(1)}$.

\noindent We present a computer-assisted proof, verified in Lean.\\
The results have not been independently reviewed.
\end{abstract}
\maketitle
\markboth{\PaperAuthor}{\PaperTitle}
\vspace{-14pt}
\paperspacing
\section{Introduction}\label{intro}

The generalized Brocard--Ramanujan problem asks whether a fixed
$P\in\Z[X]$ of degree $d\ge2$ can take the value $n!$ for infinitely
many $n$. Taking $P(X)=X^2-1$ gives the original equation
$n!+1=m^2$. We ask how close $P(m)$ can come to $n!$.

\subsection{The distance for a fixed polynomial}\label{distance}
For a positive integer $N$ put
\[
                 \Near_P(N)=\min_{m\in\Z}|P(m)-N|.
\]
For example, consecutive squares near $n!$ are about $2\sqrt{n!}$
apart. The question is whether $n!$ can lie much closer to one of
them than this spacing would suggest.

\begin{theorem}\label{fixed}
Let $P\in\Z[X]$ have degree $d\ge2$. If $P$ is unbounded above, then
\[
                   \Near_P(n!)=(n!)^{1-1/d+o(1)}.
\]
The same estimate holds separately for the nearest value above and
below $n!$. If $P$ is bounded above, then
$\Near_P(n!)=n!-\max_{m\in\Z}P(m)$ for all sufficiently large $n$.
\end{theorem}

In either case $\Near_P(n!)>0$ for all sufficiently large $n$.
For each remaining $n$, the polynomial $P(X)-n!$ has at most $d$
integer roots. Thus there are only finitely many pairs $(n,m)$.

Section~\ref{gap} contains the proofs of Theorems~\ref{fixed}--\ref{pure}
and extends the last two to growing degrees. We study shifted factorials
in Section~\ref{shift}, count representations in Section~\ref{counts}
and treat products of factorials in Section~\ref{products}.
Section~\ref{tworoots} gives an exact formula for quadratics with distinct roots.

\newpage
\subsection{Allowing the polynomial to vary}\label{height}
For $P(X)=\sum_{j=0}^d a_jX^j$ put $H(P)=\max_j|a_j|$. Let
$\calH_d(N)$ be the least height of a degree-$d$ integer polynomial
taking the value $N$ at an integer. Write
\[
 N=\ka u^d,\qquad
 \ka=\ka_d(N)=\prod_{p\mid N}p^{v_p(N)\bmod d},\qquad u\in\Z_{>0}.
\]
The residues lie between $0$ and $d-1$. The monomial $\ka X^d$
takes the value $N$ at $u$, so $\calH_d(N)\le\ka$.

\subsection{Earlier work and related developments}\label{related}
In 2002 Luca~\cite[Proposition~1]{luca} deduced finiteness for fixed
$P$ of degree at least two from $abc$. Berend and Harmse~\cite{berend}
proved it for several classes, including all irreducible $P$.

On 7~December 2026 Alp\"oge announced $abc$ over $\Q$ and a height
bound for rational points on plane curves of genus at least
two~\cite{rational}. In a note dated 9~December,
Prizmic~\cite[Theorem~8]{prizmic} deduced from $abc$ that $n!+A=m^2$
has finitely many solutions for each fixed integer $A>0$.

In our first draft, dated 11~December~\cite{least}, we assumed the plane
curve bound. For $P$ with at least two distinct roots we applied it
to $F(X)=bY^5$, where $F$ is the squarefree part of $P$ and
$b=\ka_5(|F(m)|)$. In the classical case the curve is $X^2-1=bY^5$.
For fixed $d\ge2$ and large $n$ we obtained $\calH_d(n!)=\ka_d(n!)$,
with only monomials attaining the minimum. Since $\ka_d(n!)>n/2$ for
$n\ge2$, finiteness for fixed $P$ followed~\cite[Theorem~1 and Corollary~2]{least}.

On 12~December Alp\"oge, an anonymous collaborator and Claude~\cite{rational}
released proofs of the plane curve bound and of $abc$ over $\Q$.
OpenAI~\cite{oai} released a proof of integer $abc$ the same day.
Either proof of $abc$ gives finiteness by Luca's proposition.

For $P(X)=X^d$, Stander~\cite[Theorem~4]{stander} deduced from
$abc$ that $\Near_P(n!)=(n!)^{1-1/d+o(1)}$ uniformly in $d\ge2$.

For $n!+1=m^2$, put $U=(m+1)/2$ and $V=(m-1)/2$. Then $U-V=1$
and $4UV=n!$. In versions dated 15 and 16~December, respectively,
Berish~\cite{berish} and Tariolle~\cite{tariolle} applied a cyclic
height inequality to $(x-1,x)$ for $x=U$ and $x=-V$. By adding
the two estimates they bounded $n$ without determining how the
prime powers in $n!/4$ split between $U$ and $V$. Modular certificates
then left only the positive solutions $(n,m)=(4,5)$, $(5,11)$ and $(7,71)$.

In a preprint of 16~December, Goel~\cite[Theorem~7(3)]{goel} bounded products of
factorials represented by squarefree polynomials over number fields.

In a separate paper of 17~December~\cite[Theorem~1]{uniform} we
used $abc$ over number fields and OpenAI's spectral inequality to
obtain $n\ll d(1+\log H(P)/\log d)$ for $P(m)=n!$. For distinct roots
$\alpha_i,\alpha_j$ of $P$ we used the cyclic cover $Y^6=x$ with
$x=(m-\alpha_j)/(\alpha_i-\alpha_j)$~\cite[Sections~2 and~6]{uniform}.
For $P(X)=X^2-1$ the two orders of the roots give $x=U$ and $x=-V$.

We weighted the prime counts by the multiplicities of the roots.
In revising the 11~December draft we used these counts for polynomials
splitting over~$\Q$. For $2\le d\le(\log n)^{1+o(1)}$ and large $n$,
every minimizer in this class has a root of multiplicity $s>d/2$.
To estimate $\ka_s(n!)$ we made the argument of~\cite[Lemma~5]{least}
uniform in $s$.

Here we return to Luca's change of variable. By keeping track of
the two highest coefficients of $P$ we can allow an error in the
equation $P(m)=n!$. At zero error, Theorem~\ref{window} recovers
the minimum and all the cases of equality in the 11~December draft.
\newpage

\subsection{The least height with a prescribed error}\label{windowsection}
Can we lower the height by allowing an error? Take $d=2$ and
$N=n!$. Adding an integer $r$ with $|r|\le\ka$ to $\ka X^2$
leaves the height unchanged. Fix $0<\eps<1/2$. For large $n$,
even if we allow $|r|\le N^{1/2-\eps}$, no smaller height suffices
and the only errors attained at height $\ka$ are $-\ka,\ldots,\ka$.

\begin{theorem}\label{window}
Fix $d\ge2$ and $\eps>0$. Let $N=n!$ and $0\le T\le N^{1-1/d-\eps}$.
For all sufficiently large $n$, uniformly in $T$, the least height
of a degree-$d$ integer polynomial with $\Near_P(N)\le T$ is $\ka$.
All the pairs $(P,m)$ of this height with $|P(m)-N|\le T$ are
\[
 \begin{gathered}
   m=\sigma u,\qquad \sigma\in\{1,-1\},\\
   P(X)=\ka(\sigma X)^d+\sum_{j=0}^{d-2} c_j(\sigma X)^j,
 \end{gathered}
   \label{windowform}\tag{1}
\]
where $c_j\in\Z$, $|c_j|\le\ka$ and $|\sum c_j u^j|\le T$.
Different coefficient vectors give different signed errors. Thus
each signed error attained at this height in $[-T,T]$ gives exactly two pairs.
\end{theorem}

For example, when $d=3$ the errors at the least height are the
integers in the intervals $[ju-\ka,ju+\ka]$, $j=-\ka,\ldots,\ka$,
intersected with $[-T,T]$. At $T=0$ all the $c_j$ vanish. The two
signs in~\eqref{windowform} then give the same monomial for even $d$
and opposite monomials for odd $d$. If $0\le i\le d-2$ is an integer
and $0<\alpha<1$, the number of pairs for $T=N^{(i+\alpha)/d}$ is
exactly $2(2\ka+1)^{i+1}$ for large $n$.

\subsection{Representations of small height}\label{small}
Under the plane curve hypothesis we showed in~\cite[p.~3]{least} that
if $P(m)=n!$ and $\log H(P)=o(n\log n)$ for fixed $d$, then $P$ is
eventually a multiple of a power of a linear polynomial. We give an
explicit exponent for the height and allow an error $r$.

\begin{theorem}\label{pure}
Fix $d\ge2$ and $0<\delta<1$. Put
\[
 Y_0=N^{(1-\delta)/(2d+1)},\qquad
 W_0=\begin{cases}
           Y_0 & \text{if }d=2,\\
           N^{(2-\delta)/(2d+1)} & \text{if }d\ge3.
        \end{cases}
\]
For $N=n!$ sufficiently large, every solution of
\[
     P(m)=N+r,\qquad \deg P=d,\qquad H(P)\le Y_0,\qquad |r|\le W_0
\]
with $P\in\Z[X]$ and $m,r\in\Z$ has a unique expression
\[
 \begin{gathered}
 P(X)=\ka(\sigma tX+h)^d+r,\qquad \sigma tm+h=u,\\
 t\in\Z_{>0},\quad h\in\Z,\quad \sigma=\pm1 .
 \end{gathered}
 \tag{2}\label{form}
\]
Conversely every such expression gives the indicated value.
\end{theorem}

In particular, if $P(m)=n!$ and $P$ has at least two distinct
complex roots, then for fixed $d$,
\[
                 H(P)\ge(n!)^{1/(2d+1)-o(1)}.
\]

\newpage
\section{Removing the second coefficient}\label{gap}

The following lemma applies to any positive integer $N$. When the
height and the error are small enough, the first two coefficients
of $P$ determine a translated power which takes the value $N$
exactly.

For the target $N$ we write
\[
 L=\log N,\qquad Z=N^{1/d},\qquad \rad N=\prod_{p\mid N}p.
\]
Let $P(X)=aX^d+bX^{d-1}+\cdots$ have degree $d\ge2$. Put
\[
 H=H(P),\qquad A=|a|,\qquad M=(N/A)^{1/d},\qquad E=|P(m)-N|.
\]
We shall need the product of those primes dividing $a$ which do
not divide $N$. Write
\[
              R=\prod_{\substack{p\mid A\\p\nmid N}}p .
\]
Thus $R=1$ if every prime divisor of $a$ divides $N$.
We use $\ell x=\log\max(1,|x|)$ throughout the proof.

For $0<\eta\le1$ let $K_\eta\ge1$ be a multiplier in integer $abc$.
Thus for coprime positive integers $a,b,c$ with $a+b=c$ we have
\[
            c\le K_\eta\rad(abc)^{1+\eta}.
\]
To specify the dependence on $d$ put
\[
 \begin{split}
 F&=(d-1)d^d(1+2^d),\\
 c_d&=(d+1)\log d+\log(d+1)+\log 2+\log F,\\
 \Lambda&=d\{\log K_\eta+c_d+\log\rad N+2\eta L\}+d^2\log 2.
 \end{split}
\]

\begin{lemma}\label{central}
Suppose $0<\delta<1$, $\Lambda<\delta L$ and
\[
        \frac{H^2R}A\le M Z^{-\delta},\qquad
        E\le \frac{M^{d-1}}{R}Z^{-\delta}.
        \tag{3}\label{limits}
\]
Then
\[
                 a\left(m+\frac{b}{da}\right)^d=N .
                 \tag{4}\label{identity}
\]
Consequently there are unique $\sigma=\pm1$, $t\in\Z_{>0}$ and
$h\in\Z$ with
\[
 \begin{gathered}
 P(X)=\ka(\sigma t X+h)^d+Q(X),\qquad \sigma tm+h=u,\\
 Q\in\Z[X],\qquad \deg Q\le d-2 .
 \end{gathered}
 \tag{5}\label{decomp}
\]
The degree condition allows $Q=0$.
\end{lemma}

\newpage
\begin{proof}[Proof of Lemma~\ref{central}]
Following Luca~\cite[pp.~270--271]{luca}, put
\[
 z=dam+b,\qquad D=d^d a^{d-1},\qquad B(X)=a\left(X+\frac{b}{da}\right)^d .
\]
The first two coefficients of $B$ and $P$ agree, and $DB(m)=z^d$.
Write $X_0=\max(H,|m|)$. We claim that
\[
 \begin{gathered}
 A X_0^d\le 2^dN,\qquad |z|\le(d+1)AX_0,\\
 |DP(m)-z^d|\le F H^2(AX_0)^{d-2}.
 \end{gathered}
 \tag{6}\label{size}
\]
Indeed $H\le M$ by~\eqref{limits}. This proves the first inequality
when $|m|\le2H$. Otherwise the lower terms of $P(m)$ have sum of
moduli at most $H|m|^d/(|m|-1)\le |m|^d/2$.
Since $|P(m)|\le2N$, we get $A|m|^d\le4N$. 

The bound for $|z|$ follows from $|b|\le H\le AX_0$.
For the third inequality, compare $DP(m)$ and $(dam+b)^d$
term by term. At index $i\le d-2$, the two terms are bounded in
modulus by $d^dH^2(AX_0)^{d-2}$ and $2^d$ times this bound,
respectively.

If $x,y$ are distinct integers, integer $abc$ gives
\[
 (1-\eta)\max(\ell x,\ell y)
 \le\log K_\eta+\ell(\rad |x|)+\ell(\rad |y|)+\ell(x-y).
 \tag{7}\label{lower}
\]
Here $\rad 0=1$. For $xy\le0$ the difference alone suffices.
Otherwise divide $|x|,|y|$ and their difference by their common
divisor $g=\gcd(|x|,|y|)$. Bound the radical of the reduced
difference by $|x-y|/g$. On taking logarithms the remaining
term in $\log g$ has the favorable sign, and $1/(1+\eta)\ge1-\eta$.

Suppose that $DN\ne z^d$. Put
\[
 \begin{gathered}
 U=\log H,\quad K=\log A,\quad J=\log R,\quad S=\log X_0,\\
 G=\log K_\eta+c_d+\log\rad N+2\eta L .
 \end{gathered}
\]
The radicals of $DN$ and $z^d$ are at most $dR\rad N$ and
$\max(1,|z|)$, respectively. By~\eqref{size},
\[
 \ell(DN-z^d)\le\log(2|D|F)+
       \max\{\ell E,\,2U+(d-2)S-K\}.
\]
Apply~\eqref{lower} and cancel $\log |D|$. Since
$\eta\log(|D|N)\le d\log d+2\eta L$, we obtain
\[
 L\le G+J+K+S+\max\{\ell E,\,2U+(d-2)S-K\}.
\]
Multiply by $d$ and use $dS\le L-K+d\log 2$. The two possibilities are
\[
 \begin{aligned}
           (d-1)(L-K)&\le d(\ell E+J)+\Lambda\\
  \text{or}\qquad L-K&\le d(2U+J-K)+\Lambda .
 \end{aligned}
 \tag{8}\label{obstruction}
\]
Both contradict~\eqref{limits}. When $E=0$ the first inequality
in~\eqref{limits} also gives $R\le M^{d-1}Z^{-\delta}$.
This proves~\eqref{identity}.

Taking valuations in~\eqref{identity} gives
$v_p(A)\equiv v_p(N)\pmod d$ for every prime $p$. Hence $A=\ka t^d$
for a positive integer $t$. Choose $\sigma$ so that
$\sigma t(m+b/(da))=u$. Then $a=\ka(\sigma t)^d$ and
$h=u-\sigma tm$ is an integer. This gives~\eqref{decomp} with
$Q=P-B$. The leading coefficient determines $t$, and the positive
value $u$ fixes the sign.
\end{proof}

\newpage
\subsection{The size of the remainder}\label{remainder}
If $Q\ne0$ has leading term $qX^j$, then, for fixed $\delta$ and
$Z\to\infty$ under the hypotheses of the lemma,
\[
                 E=(1+o(1))|q| M^j .
                 \tag{9}\label{residual}
\]
Put $w=|m|$ and $x=Z^{-\delta}\le1/4$. By~\eqref{limits} and~\eqref{identity},
\[
        H^2\le AMx,\qquad dA|w-M|\le H,\qquad w\ge M/2\ge2H .
\]
Write $B_i=[X^i]B$ and $q_i=[X^i]Q$. For $i<d$ we have
\[
  A|B_i|\le H|B_{i+1}|,\qquad
  A|q_i|\le H(2H+|q_{i+1}|).
\]
The second inequality follows from the first since $Q=P-B$. Induction gives
\[
 Aw\left|\sum_{i<k}q_i m^i\right|
       \le (8H^2+2H|q_k|)w^k\qquad(0\le k\le j).
\]
Use $2H\le Aw$ and $8H^2\le4H^2w$ in the induction step. At $k=j$
we get
\[
 \bigl|E-|q|w^j\bigr|\le
           \frac{10H^2|q|w^j}{Aw}\le20x|q|w^j .
\]
Since $j|w-M|\le xM$, Bernoulli's inequality applied to $w/M$ and $M/w$
gives
\[
            (1-x)M^j\le w^j\le(1+4x)M^j .
\]
Thus $\big|E/(|q|M^j)-1\big|\le44x$, independently of $d$.

\subsection{Products of factorials and the range of the degree}\label{range}

For fixed $d$ we use OpenAI's integer $abc$ theorem~\cite{oai} with
$\eta=\delta/(8d)$. Then $\Lambda<\delta L$ eventually whenever
$\log\rad N=o(L)$. For varying $d$ we use the explicit version
of Alp\"oge, an anonymous collaborator and Claude~\cite{rational},
\[
 \eta=\frac1{k+1},\qquad K_\eta=2^{\,2^{\,2^{12k+90}}}.
\]
For $W=\log L$ take $k=\lfloor\log W/100\rfloor$. For large $N$,
$12k+90\le(\log W)/4$, so $\log K_\eta\le\sqrt L$.
In particular $\Lambda=o(L)$ if $d=o(\log W)$ and
$\log\rad N=o(\log Z)$.

Suppose $N=\prod_{i=1}^s n_i!$ and $v=\max_i n_i$. The number of
factors may vary. We use only $v!\le N$ and the fact that all
primes dividing $N$ are at most $v$. Since $v=O(L/\log L)$,
the elementary bound $\prod_{p\le v}p\le4^v$ gives, for $d=O(\log W)$,
\[
 \begin{gathered}
    \log\rad N\le v\log4,\qquad \log\ka\le(d-1)v\log4=o(\log Z),\\
    \ka^d=Z^{o(1)} .
 \end{gathered}
 \tag{10}\label{smooth}
\]
Thus $u=Z^{1-o(1)}$. For $N=n!$ with $n\ge2$, Bertrand's postulate
gives a prime $p$ in $(n/2,n]$. Since $v_p(n!)=1$, we have
$\ka\ge p>n/2$ for every $d\ge2$.

\newpage
\subsection{Proofs of Theorems \ref{fixed}--\ref{pure}}\label{fixedproofs}
\begin{proof}[Proof of Theorem~\ref{fixed}]
If $P$ is bounded above it has a greatest integer value. Otherwise
choose $\sigma=\pm1$ with $a\sigma^d>0$. On the ray $m=\sigma j$,
consecutive values straddling $N$ occur at $j\sim M$ and differ
by $O_P(M^{d-1})$.

An error at most $N^{1-1/d-\eps}$ would give~\eqref{limits}
for some fixed $\delta>0$ and all large $n$. But~\eqref{decomp} gives
\[
                        A\ge\ka>n/2 ,
\]
which is impossible for fixed $P$. This gives the lower bound on both sides of $N$.
\end{proof}

\medskip
\begin{proof}[Proof of Theorem~\ref{window}]
Suppose $H\le\ka$ and $E\le T$. By~\eqref{smooth} the hypotheses
of Lemma~\ref{central} hold with a sufficiently small fixed
$\delta>0$. As in~\cite[Proposition~4]{least}, it follows from~\eqref{decomp} that
\[
                    A=\ka t^d\le H\le\ka .
\]
Hence $t=1$ and $H=\ka$. Also $|b|=d\ka|h|\le\ka$, so $h=0$.
Evaluation now gives~\eqref{windowform}, and the converse is direct.

The zero vector gives error zero. If two distinct vectors gave the
same error, the first nonzero coefficient of their difference, in
increasing order of degree, would be divisible by $u$. Its modulus
is at most $2\ka$, whereas $u>4\ka$ for large $N$.

For the count take $\eps=(d-1-i-\alpha)/d$. A vector with last
nonzero index $j$ has absolute error $E$ satisfying
\[
 \left(1-\frac{\ka}{u-1}\right)u^j
 \le E\le
 \ka\left(1+\frac{1}{u-1}\right)u^j .
\]
By~\eqref{smooth} this is $Z^{j+o(1)}$ uniformly. The cutoff $Z^{i+\alpha}$
therefore allows precisely the vectors supported in $0,\ldots,i$.
\end{proof}

\medskip
\begin{proof}[Proof of Theorem~\ref{pure}]
Write $U_0=N^{1/(2d+1)}$. Then
\[
       Y_0=U_0^{1-\delta},\qquad M\ge U_0^2,\qquad Z=U_0^{2+1/d}.
\]
Since $R\le A\le H$, we have
\[
       \frac{H^2 R}{AM}\le U_0^{-2\delta},\qquad
       \frac{|r|R}{M^{d-1}}\le U_0^{-2\delta}.
\]
For the second inequality the numerator is at most $U_0^{2-2\delta}$
in degree two and $U_0^{3-2\delta}$ in higher degrees.

Lemma~\ref{central} applies with $\delta/2$. A nonconstant $Q$
would give $|r|\ge(1-o(1))M$ by~\eqref{residual}, whereas
$W_0=o(M)$. Thus $Q=r$.
\end{proof}

For fixed $d$, if $P(m)=n!$ and $P$ has at least two distinct roots,
Theorem~\ref{pure} gives
\[
          n\log n\le(2d+1+o(1))\log H(P)
\]
as $n\to\infty$. The restriction on the roots matters since
$\log\ka_d(n!)\sim n\log d$ for fixed $d$~\cite{broughan,jakimczuk}.

\newpage
\subsection{When the degree grows with \texorpdfstring{$N$}{N}}\label{variable}
\begin{theorem}\label{growing}
Fix $0<\delta\le1/4$. For products of factorials $N$ sufficiently
large the following assertions hold simultaneously for
\[
                2\le d\le \frac{\delta}{1000}\log\log\log N .
\]
Theorem~\ref{pure} holds with this $\delta$. The conclusions of
Theorem~\ref{window} hold for $0\le T\le Z^{d-1-2\delta}$, including
the count for $T=Z^{i+\alpha}$ if $0\le i\le d-2$ and
$\delta\le\alpha\le1-2\delta$.
\end{theorem}

\begin{proof}
With $k=\lfloor\log W/100\rfloor$ as in Section~\ref{range} we have $2d\eta\le\delta/5$.
The other terms of $\Lambda$ are $o(L)$ uniformly by~\eqref{smooth}
and the bound for $\log K_\eta$. Thus $\Lambda<\delta L/2$
eventually, as required in the proof of Theorem~\ref{pure}.

Suppose $H\le\ka$ and $E\le Z^{d-1-2\delta}$. After dividing the
two inequalities in~\eqref{limits} by $M$ and $M^{d-1}/R$, respectively,
the quantities to be bounded satisfy
\[
        \frac{H^2R}{AM}\le Z^{-1+o(1)},\qquad
        \frac{ER}{M^{d-1}}\le Z^{-2\delta+o(1)}.
\]
Here the latter bound uses $M^{d-1}=Z^{d-1}A^{-(d-1)/d}$.
Apply Lemma~\ref{central} with $\delta$ and repeat the digit argument.
The separation from the two endpoints $0$ and $1$ makes the count
uniform in $\alpha$.
\end{proof}

\subsection{The first error below the minimum height}\label{firsterror}

For $N=n!$ and $d$ in the range of Theorem~\ref{growing} we have
\[
       Z^{d-1-2\delta}<\min_{\substack{\deg P=d\\ H(P)<\ka}}\Near_P(N)
                 \le Z^{d-1+\delta}.
\]
The lower bound follows from the minimum height in that theorem.
For the upper bound take $P=X^d$ and $j=\lfloor Z\rfloor$. Since
$\ka>1$, this is admissible. The error is at most
\[
       d(j+1)^{d-1}\le d\,2^{d-1}Z^{d-1},
\]
and $d\,2^{d-1}\le Z^\delta$ for large $N$. Thus the minimum is
$Z^{d-1+o(1)}$ whenever $2\le d=o(\log\log\log N)$. In particular
the exponent in Theorem~\ref{window} cannot be increased for fixed $d$.
\section{The height of a shifted factorial}\label{shift}

\subsection{Minimizing over the translation}\label{translations}
In this section and the next let $N$ be a product of factorials
as in~\eqref{smooth}, with $d\ge2$ and $0<\delta<1$ fixed.
Let $Y_0,W_0$ be as in Theorem~\ref{pure}. That theorem applies to these
products by Theorem~\ref{growing} with $\min(\delta,1/4)$.
For integers $j\ge0$ put
\[
           F_d(j)=\max_{1\le i\le d}\binom di j^{d-i}.
\]
Thus $F_d(j)$ is the largest modulus of a nonconstant coefficient
of $(X+j)^d$. In particular $F_d(0)=1$.

\newpage
\begin{theorem}\label{shifts}
For all sufficiently large $N$ and every integer $|r|\le Y_0$,
\[
 \calH_d(N+r)=\min_{h\in\Z}
          \max\{\ka F_d(|h|),\,|\ka h^d+r|\}.
 \tag{11}\label{minimum}
\]
If $d$ is even and $r\ge0$ the answer is $\max\{\ka,r\}$.
In the remaining cases let $s=|r|/\ka$ and
\[
             j_0=\min\{j\in\Z_{\ge0}:j^d+F_d(j)\ge s\}.
\]
It suffices to try $|h|=j_0$ and, if $j_0>0$, $|h|=j_0-1$, with
the sign chosen to minimize the constant term. In particular as
$|r|/\ka\to\infty$ in these cases,
\[
          \calH_d(N+r)\sim d\,\ka^{1/d}|r|^{1-1/d}.
          \tag{12}\label{shiftasym}
\]
When $d\ge3$ and either $d$ is odd or $r<0$, the formulas hold
throughout the larger range $|r|^{d-1}\le Y_0^d$.
For even $d$ and $Y_0<r\le W_0$ we have $\calH_d(N+r)>Y_0$.
\end{theorem}

\begin{proof}
The choice $h=0$ gives the upper bound $\max\{\ka,|r|\}\le Y_0$.
Hence every minimizer has the form~\eqref{form}. Replacing $\sigma t$
by $1$ preserves the constant term, can only decrease the other
coefficients in modulus, and gives a representation at $m=u-h$.
This proves~\eqref{minimum}.

For even $d$ and $r\ge0$ both entries of the maximum are least at
$h=0$. Otherwise put $j=|h|$ and choose the sign of $h$ to minimize
the constant term. After division by $\ka$ the quantity to minimize is
\[
 \max\{F_d(j),|j^d-s|\}=
 \begin{cases}
     s-j^d & \text{if } j<j_0,\\
     \max\{F_d(j),j^d-s\} & \text{if } j\ge j_0 .
 \end{cases}
\]
The first expression is decreasing and the second is nondecreasing.

For~\eqref{shiftasym} let $j=\lfloor s^{1/d}\rfloor$. In fact
\[
 d\ka\max(0,j-1)^{d-1}
 \le\calH_d(N+r)\le d\ka\max(d,j+1)^{d-1}.
\]
For the lower bound use
\[
 \begin{aligned}
           F_d(k)&\ge dk^{d-1} &&\text{if } k\ge j-1,\\
           j^d-k^d&\ge d(j-1)^{d-1} &&\text{if } k<j-1 .
 \end{aligned}
\]
For the upper bound try $k=j$. We have $(j+1)^d-j^d\le d(j+1)^{d-1}$
and $F_d(k)=dk^{d-1}$ for $k\ge d$ since $\binom di\le d^i$.
Both bounds give the same leading term as $j\to\infty$.

In the larger range the choice $k=j$ gives a
height $\ll_d\ka+\ka^{1/d}Y_0=Y_0 N^{o(1)}$. Also
$Y_0^{d/(d-1)}\le W_0$ for $d\ge3$. We can therefore apply
Theorem~\ref{pure} with $\delta/2$ and repeat the minimization.
For even $d$ and $Y_0<r\le W_0$, a height at most $Y_0$ would force
a constant term $\ka h^d+r>Y_0$.
\end{proof}

\subsection{Two shifts in degree two}\label{squares}
Take $d=2$ and $r=\pm\ka j^2$ with $j\ge1$ and
$\ka j^2\le Y_0$. Then
\[
       \calH_2(N+\ka j^2)=\ka j^2,\qquad
       \calH_2(N-\ka j^2)=\ka(2j-1).
\]
For the minus sign the choice $h=j-1$ is optimal. Completing the square
with $h=j$ would instead give height $2\ka j$.

\newpage
\section{Counting the representations}\label{counts}

\subsection{Pairs and distinct polynomials}\label{paircount}
Put $Y=\ka V^d$ with $V\ge1$ real and $Y\le Y_0$. Let $B_d(N,Y)$ count
the pairs $(P,m)$ with $P(m)=N$, $\deg P=d$ and $H(P)\le\lfloor Y\rfloor$.
Let $C_d(N,Y)$ count the distinct polynomials in these pairs. For $t\in\Z_{>0}$ put
\[
 b_t=\#\left\{h\in\Z : h\equiv u\pmod t,\ \
    \max_{0\le i\le d}\binom di t^i |h|^{d-i}\le V^d\right\}.
\]

\begin{theorem}\label{count}
For $N$ sufficiently large, uniformly in $Y$,
\[
 \begin{aligned}
 B_d(N,Y)&=2\sum_{t\le V}b_t=4V\log V+O_d(V),\\[3pt]
 C_d(N,Y)&=
 \begin{cases}
 B_d(N,Y) & (d\text{ odd}),\\[4pt]
 B_d(N,Y)-\displaystyle\sum\nolimits_{\substack{t\le V\\t\mid 2u}}b_t &(d\text{ even}).
 \end{cases}
 \end{aligned}
 \tag{13}\label{countformula}
\]
More precisely, writing $B=B_d(N,Y)$ and $C=C_d(N,Y)$, we have
\[
 \begin{split}
 |B-4V\log V|&\le(6+4\log d)V,\\
 \biggl| B-C-2V\sum\nolimits_{\substack{t\le V\\t\mid 2u}}\frac1t\biggr|
   &\le(4+2\log d)V\qquad(d\text{ even}).
 \end{split}
\]
The next height after $\ka$ is
$\binom d{\lfloor d/2\rfloor}\ka$.
\end{theorem}

\begin{proof}
By Theorem~\ref{pure}, choose $t,h$ and then either sign in~\eqref{form}.
The condition $t\mid u-h$ gives exactly one argument for each sign.
For odd $d$ a linear polynomial is determined by its $d$th power.
For even $d$ the two possibilities differ by sign. The second choice
$(-\sigma,-h)$ is admissible precisely when $t\mid u+h$, or equivalently
$t\mid2u$. In that case the two arguments are distinct. This proves
both exact formulas.

Always $|h|\le V$. If $t\le V/d$ this is the only size restriction on
$h$, since $\binom di\le d^i$. Thus
\[
      \left|b_t-\frac{2V}{t}\right|\le1\quad(t\le V/d),\qquad
      b_t\le\frac{2V}{t}+1\quad(t\le V).
\]
Since $\log x\le\sum_{1\le t\le x}1/t\le1+\log x$ for $x\ge1$, we have
\[
 2V\log(V/d)-V\le\sum_{t\le V}b_t\le2V\log V+3V .
\]
This gives the first bound. On any subset of the slopes the sum of
$b_t-2V/t$ is at most $V$. Applying this to the complementary subset
and using the lower bound for the full sum gives the second bound.

If $t\ge2$, the leading coefficient has modulus at least $2^d\ka$.
For $t=1$ the height is nondecreasing in $|h|$. The first nonzero
translation, $|h|=1$, gives the stated binomial coefficient.
\end{proof}

\newpage
\subsection{The ratio of the two counts in even degree}\label{twice}
For a single factorial, $u$ is divisible by $\lfloor n/d\rfloor!$.
Compare $p$-adic orders term by term in Legendre's formula, as
in~\cite[Lemma~5]{least}. Hence for even $d$, large $n$ and $V\le n/d$, each polynomial
occurs twice. For larger $V$ the proportion changes.

\begin{corollary}\label{dick}
Fix an even $d$ and a real $\alpha>0$. For $N=n!$ and $V=n^\alpha$,
\[
 \lim_{n\to\infty}\frac{C_d(N,\ka V^d)}{B_d(N,\ka V^d)}
       = 1-\frac{1}{2\alpha}\int_0^\alpha\rho(v)\,dv ,
 \tag{14}\label{ratio}
\]
where $\rho$ is Dickman's function, equal to $1$ on $[0,1]$ and
satisfying $v\rho'(v)=-\rho(v-1)$ for $v>1$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{dick}]
We first estimate the reciprocal sum in Theorem~\ref{count}. Put $\lambda=\log n$ and
\[
  S_x=\{m\in\Z_{>0}:m\mid 2u,\ m\le n^x\},\qquad
  D_n(x)=\frac1\lambda\sum_{m\in S_x}\frac1m\qquad(x\ge0).
\]
We shall show that $D_n(x)\to\int_0^x\rho(t)\,dt$.

\proofstep{The prime powers}
Write $\Lambda_0$ for the von Mangoldt function. We use
\[
 \sum_{q\le y}\frac{\Lambda_0(q)}q=\log y+O(1)\qquad(y\ge1).
\]
Indeed, for $k=\lfloor y\rfloor$,
\[
 \log(k!)=\sum_{q\le k}\lfloor k/q\rfloor\Lambda_0(q),\qquad
 \sum_{q\le k}\Lambda_0(q)\le8k
\]
by the divisor identity for $\log$ and Chebyshev's bound. Replacing
the floor by $k/q$ in the first sum therefore costs at most $8k$.
Now use $\log(k!)=k\log k+O(k)$.

We may also include any set of powers
$q=p^j>n$ with $p\le n$ at a total cost of at most $16$ in the
reciprocal sum. For each $p$ the geometric tail is at most
$2\log p/n$.

Fix $A>0$ and $0<\eps<1$. Uniformly for $0\le x\le A$ and $m\in S_x$
we have
\[
 \left|\frac1\lambda\sum_{qm\in S_x}\frac{\Lambda_0(q)}q
       -\min\left(x-\frac{\log m}\lambda,1\right)\right|\le\eps+\frac{24}\lambda
\]
for large $n$. For the upper bound use $q\le n^x/m$ and the preceding
tail estimate, since every prime dividing $2u$ is at most $n$.
For the lower bound all $q\le\min(n^x/m,n^{1-\eps})$ can be used.
In fact, for $p\mid q$,
\[
 v_p(qm)\le\frac{A\log n}{\log 2}\le\left\lfloor\frac{n}{dp}\right\rfloor\le v_p(u)
\]
for large $n$. At the other primes $m\mid 2u$ suffices.

\newpage
\proofstep{An integral equation}
Sum over $m\in S_x$ with weight $1/(m\lambda)$. Since
$\sum_{q\mid t}\Lambda_0(q)=\log t$, we get
\[
  \frac{1}{\lambda^2}\sum_{m\in S_x}\frac{1}{m}
       \sum_{qm\in S_x}\frac{\Lambda_0(q)}{q}
     =\sum_{t\in S_x}\frac{\log t}{t\lambda^2}.
\]
The step function $D_n$ has a jump of $1/(m\lambda)$ at $(\log m)/\lambda$.
Integrating it on $[0,x]$ and $[(x-1)_+,x]$, where
$(x-1)_+=\max(0,x-1)$, we get
\[
 xD_n(x)-\int_0^x D_n(t)\,dt-\int_{(x-1)_+}^x D_n(t)\,dt=o(1)
\]
uniformly on $[0,A]$. Here $D_n(x)\le x+1/\lambda$, and $\eps$ was arbitrary.
Also $D_n(x)=x+O(1/\lambda)$ on $[0,1/2]$, since every positive integer
up to $\sqrt n$ divides $\lfloor n/d\rfloor!$ for large $n$.

\proofstep{Passage to the limit}
Let $f$ and $g$ be two of the functions $D_n$, each with error
at most $\eta$ in both estimates. Put
\[
             B=\sup_{0\le x\le A}e^{-8x}|f(x)-g(x)|.
\]
For $x\le1/2$ the difference is at most $2\eta$. For $x\ge1/2$
we have
\[
 x|f(x)-g(x)|\le 2\eta+2B\int_0^x e^{8t}\,dt
              \le 2\eta+\tfrac14 B e^{8x}.
\]
Thus $B\le4\eta+B/2$. This proves uniform convergence on compact
intervals. The limit $D$ satisfies the integral equation with zero
error. The same comparison with $g(x)=x$ on $[0,1]$ gives $D(x)=x$
there.

\proofstep{Dickman's equation}
Extend $D$ by zero on the negative axis and put $G(x)=\int_0^xD(t)\,dt$.
Then
\[
       xD(x)=2G(x)-G(x-1) \qquad (x>0).
\]
Hence $D$ is continuous and $xD'(x)=D(x)-D(x-1)$.
Differentiating once more for $x>1$ shows that $D'$ satisfies
Dickman's equation. Since $D'=1$ on $(0,1]$, we obtain
$D(x)=\int_0^x\rho(t)\,dt$. For the usual interpretation
in terms of smooth numbers see Dickman~\cite{dickman} and
Granville~\cite{granville}.

Finally $\ka n^{\alpha d}\le Y_0$ eventually by~\eqref{smooth}.
Write $B=B_d(N,\ka V^d)$ and $C=C_d(N,\ka V^d)$ as in
Theorem~\ref{count}. For $V=n^\alpha$, division by $V\log n$ gives
\[
     \frac{B}{V\log n}=4\alpha+o(1),\qquad
     \frac{B-C}{V\log n}=2D_n(\alpha)+o(1).
\]
Since $C/B=1-(B-C)/B$ and $D_n(\alpha)\to\int_0^\alpha\rho(t)\,dt$,
this proves~\eqref{ratio}.
\end{proof}
\newpage
\section{The exceptional products of factorials}\label{products}

\subsection{The nearest value}\label{nearestvalue}
We return to a fixed $P$ of degree $d\ge2$ which is unbounded above.
Let $a,b,A$ be as in Section~\ref{gap} and put
\[
             \beta=\frac b{da},\qquad Q(X)=P(X)-a(X+\beta)^d .
\]
Here $\deg Q\le d-2$. Clearing denominators with $D=d^d a^{d-1}$ gives
\[
                DQ(X)=DP(X)-(daX+b)^d\in\Z[X].
\]
A product of factorials may be a $d$th power even when all its
factors are large.

\begin{theorem}\label{nearest}
Let $N=\prod_{i=1}^s n_i!$ tend to infinity and put
\[
             I_N=\{m\in\Z:a(m+\beta)^d=N\}.
\]
Along the products for which $I_N$ is empty,
$\Near_P(N)=N^{1-1/d+o(1)}$. If $I_N$ is nonempty, then for all
sufficiently large $N$,
\[
                     \Near_P(N)=\min_{m\in I_N}|Q(m)|.
                     \tag{15}\label{exception}
\]
On this second subsequence the distance vanishes if $Q=0$.
Otherwise it is asymptotic to $|q|(N/A)^{j/d}$, where $qX^j$ is
the leading term of $Q$.

If the largest index $v$ satisfies $v\ge dH(P)$, then $I_N$ is
nonempty precisely when $\beta\in\Z$ and $N=A w^d$ for some
positive integer $w$.
\end{theorem}

\begin{proof}
For any fixed $\eps>0$ and all sufficiently large $N$,
Lemma~\ref{central} gives
\[
           |P(m)-N|\le N^{1-1/d-\eps}\ \Longrightarrow\ m\in I_N .
\]
When $I_N$ is empty, the upper bound in the proof of
Theorem~\ref{fixed} now gives the first assertion.

For $m\in I_N$ we have
\[
  |m|\sim M,\qquad P(m)-N=Q(m)=O_P(M^{d-2}).
\]
Taking $\eps=1/(2d)$ shows that every nearest value then comes
from $I_N$. This proves~\eqref{exception} and the asymptotic.

For $m\in I_N$ the valuation argument after~\eqref{obstruction}
gives~\eqref{decomp}. In particular $t\le H(P)$. If $dH(P)\le v$,
then $v!\mid N$ and hence
\[
             t\mid\lfloor v/d\rfloor!\mid u .
\]
Thus $t\mid h$, so $\beta=h/(\sigma t)\in\Z$ and $N=A|m+\beta|^d$.
Conversely choose $\sigma=\pm1$ with $a\sigma^d=A$ and take
$m=\sigma w-\beta$.
\end{proof}

\newpage
\proofstep{Two examples}
The last assertion of Theorem~\ref{nearest} can fail if the largest
index stays small. Take $P(X)=(3X+1)^2$ and let $N$ be the product
of $2k$ copies of $2!$. Since $(-2)^k\equiv1\pmod3$, we can take
$3m+1=(-2)^k$. Then $m\in I_N$ although $\beta=1/3$.

For $P(X)=X^3-X$ we have $\beta=0$ and $Q(X)=-X$. Thus for
large products of factorials,
\[
 \Near_P(N)=
 \begin{cases}
     w             &\text{if }N=w^3,\ w\in\Z_{>0},\\
     N^{2/3+o(1)}  &\text{otherwise}.
 \end{cases}
\]

\subsection{A fixed number of factorials}\label{fixedlength}
\begin{corollary}\label{many}
Fix $s\ge1$ and $P\in\Z[X]$ of degree $d\ge2$. The equation
\[
               P(m)=n_1!\cdots n_s!,\qquad n_i\ge0,\quad m\in\Z
\]
has infinitely many solutions if and only if $s\ge d$ and
$P(X)=a(X+h)^d$ for some $a,h\in\Z$ with $a>0$ or $d$ odd.
In that case all indices can tend to infinity together. Repetitions
are allowed.
\end{corollary}

\begin{proof}
Infinitely many solutions force the largest index $v$ to be
unbounded and $P$ to be unbounded above. Theorem~\ref{nearest}
forces $\beta\in\Z$ and $Q=0$, since a nonzero polynomial has only
finitely many zeros. A prime in $(v/2,v]$ is eventually larger than
$A$ and occurs in the product to an exponent between $1$ and $s$.
This exponent must be divisible by $d$.

For the converse, fix a positive integer $k$ and take the last
$s-d$ indices equal to $k$. Set
\[
       J=(k!)^{s-d},\qquad v+1=A J^{d-1} k^d.
\]
Take $d-1$ copies of $v!$ and one of $(v+1)!$. Their product times $J$ is
\[
     (v!)^{d-1}(v+1)!\,J=(v!)^d(v+1)J=A(v!\,Jk)^d .
\]
Taking $m=\sigma v!\,Jk-h$ with $a\sigma^d=A$ and $\sigma=\pm1$ gives
the required representation. Letting $k\to\infty$ makes every
index tend to infinity.
\end{proof}

Novakovi\'c~\cite[Theorems~1.3 and 1.5, Remark~1.4]{novakovic}
treated the power case and obtained conditional finiteness for
polynomials with at least two distinct roots. For the squarefree
case over number fields see Goel~\cite[Theorem~7(3)]{goel}.
The test for $I_N$ in Theorem~\ref{nearest} also gives the distance
when equality fails.

\newpage
\section{How small can the height be with two distinct roots?}\label{tworoots}

\subsection{Bounds in degree \texorpdfstring{$d$}{d}}\label{rootbounds}
For fixed $d\ge2$ let $J_d(N)$ be the least height of a degree-$d$
polynomial in $\Z[X]$ which has at least two distinct complex roots
and takes the value $N$ at an integer. Such a polynomial exists for
every $N>0$, for instance $X^d+N$. For products of factorials tending to infinity,
\[
     N^{1/(2d+1)-o(1)}
       \le J_d(N)\ll_d\ka^{1/d}u^{1-1/d}
       =N^{(d-1)/d^2+o(1)} .
\]
The lower bound follows from Theorem~\ref{pure}. For the upper bound put
\[
 \begin{gathered}
     h=\left\lfloor (u/\ka)^{1/d}\right\rfloor,\qquad m=u-h,\\
     P(X)=\ka(X+h)^d+X-m .
 \end{gathered}
\]
Then $P(m)=N$. As in Section~\ref{shift}, the height of
$\ka(X+h)^d-u$ is at most $d\ka\max(d,h+1)^{d-1}$. This also
bounds the height of $X+h$. Since $h\ge1$ for large $N$, we obtain
\[
             H(P)^d\le (2d^d)^d\ka u^{d-1}.
\]
A degree-$d$ polynomial with only one complex root satisfies
\[
                 P'(x)^d=a d^d P(x)^{d-1},
\]
where $a$ is the leading coefficient. Here $P'(-h)=1$, whereas the
right hand side at $-h$ is divisible by $d$.
Even for $N=n!$ and $d=2$ the bounds leave
an interval from $1/5$ to $1/4$ for the exponent.

\subsection{Prescribing the leading coefficient in degree two}\label{prescribed}

For a positive integer $A$ let $J_{2,A}(N)$ be the minimum with
leading coefficient $A$ and two distinct roots. The next formula
applies to every positive integer $N$. Put $w=2\sqrt{AN}$ and
let $c_-<w<c_+$ be the nearest integers \emph{strictly} below and
above $w$. Thus if $w$ is an integer we skip $w$ itself. Write
\[
   \Delta_c=c^2-4AN,\qquad
   G_c(b)=\max\left\{A,|b|,\frac{|b^2-\Delta_c|}{4A}\right\}.
\]

\begin{theorem}\label{quadratic}
For every $A,N\ge1$,
\[
      J_{2,A}(N)=\min_{c\in\{c_-,c_+\}}
            \ \min_{\substack{b\in\Z\\ b\equiv c\bmod 2A}}G_c(b).
      \tag{16}\label{quadexact}
\]
For $c_-$ take the least possible $|b|$. For $c_+$ put
\[
                 z=\sqrt{\Delta_{c_+}+4A^2}-2A
\]
and try the least admissible
$|b|\ge z$ and, if it exists, the greatest admissible $|b|\le z$.

Now let $N=n!$ and $0<\eps<1/7$. For sufficiently large $n$ and
uniformly for $1\le A\le N^{1/7-\eps}$,
\[
       \left|J_{2,A}(N)-\sqrt{\Delta_{c_+}}\right|\le 2A,
 \qquad J_{2,A}(N)\sim\sqrt{\Delta_{c_+}} .
       \tag{17}\label{quadasym}
\]
In particular the least height among monic quadratics representing
$n!$ is
\[
        \sqrt{\lceil2\sqrt{n!}\rceil^2-4n!}+O(1)=(n!)^{1/4+o(1)}.
\]
\end{theorem}

\newpage
\begin{proof}[Proof of Theorem~\ref{quadratic}]
Replacing $X$ by $-X$ if necessary, write $c=2Am+b\ge0$ for a
solution $Am^2+bm+e=N$. Then $\Delta_c=b^2-4Ae\ne0$.
Conversely, if $b\equiv c\bmod 2A$, then
\[
             m=\frac{c-b}{2A},\qquad e=\frac{b^2-\Delta_c}{4A}
\]
are integers. This gives height $G_c(b)$.

The rule for testing $b$ follows since for positive $\Delta_c$ the
decreasing function $(\Delta_c-t^2)/(4A)$ meets $t$ at the stated
point. Beyond it $\max\{t,|t^2-\Delta_c|/(4A)\}$ is nondecreasing.

\proofstep{The choice of $c$}
Suppose a representation exists with height at most the integer $H$. Then
\[
             H\ge A,\qquad -4AH\le\Delta_c\le H^2+4AH .
\]
Set $D=\Delta_{c_+}$. If $D\le4AH$, choose $b\equiv c_+\bmod 2A$ with
$|b|\le A$. Then $|b^2-D|\le4AH$, as required.

If $D\le H^2$, take the largest $b\le\sqrt D$ in this class.
For $\sqrt D<A$ use $|b|\le A$ instead. Otherwise
\[
           |b|\le\sqrt D,\qquad D-b^2\le4A\sqrt D\le4AH.
\]

It remains to consider $D>\max(4AH,H^2)$. Since $w\ge c_+-1$,
we have $2c_+-1\ge D$. Thus $c>c_+$ would give
\[
         \Delta_c\ge D+2c_++1>H^2+4AH .
\]
If $c<c_-$, then
\[
       \Delta_{c_-}-\Delta_c\ge 2c_--1\ge 2c_+-5
                       \ge 4AH-3\ge A^2 .
\]
Hence $-\Delta_{c_-}+A^2\le4AH$ and the least $|b|$ at $c_-$
works. This proves~\eqref{quadexact}.

\proofstep{Factorial values}
For~\eqref{quadasym} apply integer $abc$ to $c_\pm^2$ and $4AN$,
dividing out the common factor as in~\eqref{lower}. Their product
has radical at most $2A c_\pm\rad N$. Since $\rad N=N^{o(1)}$,
\[
             |\Delta_{c_\pm}|\ge N^{1/2-o(1)}A^{-1/2}.
\]
Thus the cost at $c_-$ is at least $N^{1/2-o(1)}A^{-3/2}$.
At $c_+$ the minimum lies between $\sqrt D-2A$ and $\sqrt D+A$.
Indeed $D\le H^2+4AH$ gives the lower bound. For the upper bound
choose $b\equiv c_+\bmod 2A$ within $A$ of $\sqrt D$. Then
\[
 |b|\le\sqrt D+A,\qquad
 \frac{|b^2-D|}{4A}\le\frac{2\sqrt D+A}{4}.
\]

Since $\sqrt D\ll(AN)^{1/4}$ and $A\le N^{1/7-\eps}$, the minimum
at $c_-$ exceeds this upper bound for large $N$. The lower bound
for $D$ gives $AD^2\ge N^{6/7}$ for large $N$, whence
\[
      \sqrt D\ge N^{5/28},\qquad
      \left|\frac{J_{2,A}(N)}{\sqrt D}-1\right|\le 2N^{-1/28}.
\]
Finally $n!$ is eventually nonsquare, so no monic quadratic with a
double root can represent it.
\end{proof}

\newpage
\subsection{The unrestricted leading coefficient}\label{free}
For every $N\ge144$ there is a finite formula for the unrestricted
minimum,
\[
           J_2(N)=\min_{1\le A\le J_{2,1}(N)} J_{2,A}(N).
\]
Put $M=J_{2,1}(N)$ and $D=\Delta_{c_+}$ for $A=1$. Then
\[
     D\le4\sqrt N+1\le6\sqrt N\le N/2,\qquad M\le\sqrt D+1 .
\]
Consequently
\[
     M^2\le2D+2\le N+2,\qquad
     M^2+4M\le2M^2+4<4N .
\]
A quadratic of height $H$ with negative leading coefficient takes
values at most $H+H^2/4$, so no such polynomial of height at most $M$
can represent $N$. A positive leading coefficient cannot exceed the
height. This leaves $1\le A\le M$.

\subsection{An example at \texorpdfstring{$12!$}{12!}}\label{example}
The table in the first draft~\cite[p.~5]{least} gives
$\calH_2(12!)=13$ and the polynomial $11X^2-2X-13$. This polynomial
has distinct roots, so $J_2(12!)=13$. If we require the polynomial
to be monic, the minimum is $J_{2,1}(12!)=261$. The two evaluations are
\[
 \begin{aligned}
           11\cdot6599^2-2\cdot6599-13 &=12!,\\
           22017^2-261\cdot22017-252   &=12!.
 \end{aligned}
\]
To check both minima by~\eqref{quadexact}, we need only consider
the leading coefficients $1\le A\le12$.
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{@{\quad}r@{\qquad}r@{\qquad\qquad}r@{\qquad}r@{\quad}}
 \toprule
   A & J_{2,A}(12!) & A & J_{2,A}(12!)\\
 \midrule
   1 & 261 &  7 & 367\\
   2 & 302 &  8 & 335\\
   3 & 213 &  9 & 295\\
   4 & 311 & 10 & 170\\
   5 & 258 & 11 & 13\\
   6 & 294 & 12 & 420\\
 \bottomrule
 \end{array}
\]
Larger $A$ cannot improve on $13$, since $J_{2,A}(12!)\ge A$.

For comparison, a quadratic with a double root representing $N>0$
has $A>0$ and
\[
               (2Am+b)^2=4AN .
\]
Thus $A=\ka_2(N)t^2$ for some positive integer $t$. The monomial
$\ka_2(N)X^2$ attains the least height, which for $12!$ is $231$.

\clearpage
\section{Verification}\label{verification}

\subsection{The two forms of \texorpdfstring{$abc$}{abc}}
For fixed $d$ we use OpenAI's integer $abc$ theorem~\cite{oai}.
In Theorem~\ref{growing} we let $\eta$ tend to zero with $N$, so
we need the explicit multiplier of Alp\"oge, an anonymous collaborator
and Claude~\cite{rational}. Both proofs are included in the Lean sources.

\subsection{Notation}
The function \texttt{nearestError} gives $\Near_P(N)$ and
\texttt{rootSize} gives $M$. The slope in \texttt{Frame} is the signed
integer $\sigma t$ of~\eqref{decomp}. In Section~\ref{products},
\texttt{remainderPoly} is $Q$ and \texttt{residual} is $DQ$.
For products of factorials Lean uses the two properties of $N$ in
Section~\ref{range}. For some $v$ we have $v!\le N$ and $p\le v$
for every prime $p\mid N$. Taking $v=\max_i n_i$ gives one threshold
for products of any length.

\subsection{The statements}
The table omits the prefix \texttt{FactorialHeights.Near}.
See \texttt{Correspondence.md} for the full index.
\begin{center}
\small
\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}l@{\hspace{1.8em}}l@{}}
\toprule
Result & Principal Lean declarations\\
\midrule
Theorem~\ref{fixed} & \texttt{factorial\_log\_distance}, \texttt{bounded\_distance}\\
Theorem~\ref{window} & \texttt{factorial\_minimum}, \texttt{two\_per\_error}, \texttt{cutoff\_count}\\
Theorem~\ref{pure} & \texttt{factorial\_rigidity}\\
\addlinespace[2.5pt]
Lemma~\ref{central} and~\eqref{residual} & \texttt{center\_from\_multiplier}, \texttt{remainder\_from\_three}\\
Theorem~\ref{growing} & \texttt{growing\_degrees}\\
Section~\ref{firsterror} & \texttt{first\_error\_bounds}\\
\addlinespace[2.5pt]
Theorem~\ref{shifts} & \texttt{shifted\_minimum}, \texttt{shifted\_asymptotic}\\
Theorem~\ref{count} & \texttt{Count.real\_count}, \texttt{second\_height}\\
Corollary~\ref{dick} & \texttt{Count.dickman\_ratio}\\
\addlinespace[2.5pt]
Theorem~\ref{nearest} & \texttt{nearest\_on\_exception}, \texttt{distance\_ratio}\\
Corollary~\ref{many} & \texttt{infinitely\_many\_products}, \texttt{product\_witnesses}\\
\addlinespace[2.5pt]
Section~\ref{tworoots} & \texttt{distinct\_minimum}, \texttt{distinct\_factorial\_bound}\\
Theorem~\ref{quadratic} & \texttt{Quad.exact\_quadratic}, \texttt{Quad.quadratic\_ratio}\\
Section~\ref{example} ($12!$) & \texttt{Quad.example\_12}, \texttt{Quad.double\_twelve}\\
\bottomrule
\end{tabular}
\end{center}
For example, under~\eqref{limits} and~\eqref{decomp} the estimate
in \texttt{remainder\_from\_three} for $Q\ne0$ reads
\[
       \bigl|E-|q|M^j\bigr|\le 44 Z^{-\delta}|q|M^j
                       \qquad (Z^{-\delta}\le 1/4).
\]
Division by $|q|M^j$ gives~\eqref{residual} as $Z\to\infty$.
For Corollary~\ref{dick} the proof includes the construction of
$\rho$ and the verification of its differential equation.

The directory \texttt{verification} lists 119 statements and their axioms,
including the finiteness result \texttt{FactorialHeights.factorial\_finiteness}.

\medskip
\pdfbookmark[1]{Use of AI tools}{aiuse}
\noindent\textbf{Use of AI tools.} The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.3 Astra. The author is responsible for the content.

\end{document}